\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.18in,textheight=8.86in,centering,headsep=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{174C6D}
\definecolor{wire}{HTML}{006E70}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\diag}{diag}
\newcommand{\cost}{\mathcal C}

\newcommand{\ceil}[1]{\left\lceil#1\right\rceil}
\newcommand{\one}{\mathbf 1}
\allowdisplaybreaks[1]
\usepackage{tikz}
\hypersetup{pdftitle={Finite wire costs for a shared index near collinearity},
  pdfauthor={Xi-jia SHEN},pdfsubject={Exact complex tensor restrictions on three and four Euclidean sites}}
\title[Finite wire costs near collinearity]{Finite wire costs for a shared index\\ near collinearity}
\author{Xi-jia SHEN}
\date{December 2026}
\begin{document}
\begin{abstract}
How much weighted wire length does it take to share one label among
several sites in the plane? We minimize over positive integer wire
dimensions and one exact complex linear restriction. For a triangle
of base one and height $h$, the minimum per bit converges uniformly
on bounded height ranges to the half-perimeter of the convex hull.
After division by the increase in half-perimeter from $h=0$, the
increase in cost per bit tends to $1$ if the number of copies tends
to infinity first and to $2$ in the reverse order. At four sites,
moving a point into the convex hull can decrease the minimum to first
order while the half-perimeter stays constant. Both effects follow
from a rank estimate for a wire joining two nearly saturated sites.
\end{abstract}
\maketitle

\section{Two ways to approach a line}\label{sec:start}

Place three sites on a line, one between the other two. A label can
be shared by sending it along the two short segments and checking at
the middle site that the incoming labels agree. When the middle site
moves a small distance off the line, this construction pays twice the
increase in the half-perimeter of the triangle, per bit. Can a wire
between the endpoints reduce that factor? The answer depends on
whether we fix the size of the label before moving the site.

\subsection{The optimization problem}
We use the wire model of \cite[\S\S1.1--1.2]{ATG}.
Let $P=(P_1,\ldots,P_k)$ be distinct points of the Euclidean plane,
where $k=3$ or $4$. Put $[N]=\{1,\ldots,N\}$. The target at the $k$
sites is
\[
  D_k(N)=\sum_{j=1}^N e_j^{\otimes k}\in(\C^N)^{\otimes k}.
\]
A wire of integer width $w\ge1$ between two sites places $\sum_{s=1}^w e_s\otimes e_s$
there. Take the tensor product of the wires and group all factors at
each site. In one \emph{exact restriction}, a linear map over $\C$ at
each site acts jointly on its local factors, with output in $\C^N$.
The tensor product of these maps must send the input to $D_k(N)$.
No auxiliary sites are allowed. Missing wires have width one. A
common relabeling of the pairs of indices at both ends merges parallel
wires by multiplying their widths.

Write $d_{ij}=|P_i-P_j|$ and use binary logarithms throughout. We study
\begin{equation}\label{eq:problem}
  F_N(P)=\min_{w\ \mathrm{feasible}} \cost_P(w),
  \qquad \cost_P(w)=\sum_{i<j}d_{ij}\log w_{ij},
  \qquad w_{ij}\in\Z_{\ge1}.
\end{equation}
A path through the sites, with width $N$ on each successive edge,
is feasible. At internal sites send $e_i\otimes e_j$ to
$\one_{i=j}e_i$ and at the ends preserve the labels. This bounds
the minimum from above. Since every $d_{ij}$ is positive, only
finitely many width tuples satisfy this cost bound. Thus the minimum
exists even though the maps vary continuously. Claims of uniqueness
below concern merged widths alone.

Let $\Delta(P)$ be half the perimeter of the convex hull, with the
length of a segment as its value on a segment. We first compare
$F_N(P)/\log N$ for $N\ge2$ with $\Delta(P)$, then compare their changes under
motion of one site.

\subsection{Three sites}
Take $A=(0,0)$, $B=(1,0)$ and $C=(a,h)$ with $0<a<1$.
Use the notation
\[
 l=\sqrt{a^2+h^2},\quad r=\sqrt{(1-a)^2+h^2},\quad
 \mu=\min(a,1-a),\quad
 \delta=\frac{l+r-1}{2},\quad \Delta=1+\delta .
\]
Write $F_N(a,h)$ for \eqref{eq:problem} in this configuration.
Fix an integer $d\ge2$. The target $D_3(d)^{\otimes n}$ becomes
$D_3(d^n)$ by using the same word ordering at the three sites.
For $n\ge1$ let $N=d^n$, $T=\log N=n\log d$, and put
\begin{equation}\label{eq:J}
 f_n(h)=\frac{F_N(a,h)}{T},\qquad
 J_n(h)=\frac{F_N(a,h)-F_N(a,0)}{\delta(a,h)T}
       \quad (h\ne0).
\end{equation}
Here $\delta(a,h)>0$ for $h\ne0$. The cost per copy is $(\log d) f_n(h)$.

\begin{theorem}[The two orders of limits]\label{thm:triangle}
For every $n\ge1$ we have $f_n(0)=1$. For every finite $H\ge0$,
\begin{equation}\label{eq:strip}
 0\le f_n(h)-\Delta(a,h)\le \frac{18(1+H)}{\sqrt T}
 \qquad(0<a<1,\ |h|\le H).
\end{equation}
Fix $a\in(0,1)$. For each fixed $h\ne0$, $J_n(h)\to1$ as $n\to\infty$.
For each fixed $n\ge1$, $J_n(h)=2$ whenever
$0<\delta(a,h)\le\mu/(20N)$. In particular,
\begin{equation}\label{eq:orders}
 \lim_{h\to0}\lim_{n\to\infty}J_n(h)=1,\qquad
 \lim_{n\to\infty}\lim_{h\to0}J_n(h)=2.
\end{equation}
The corresponding limits of $(f_n(h)-1)/h^2$ are
$1/(4a(1-a))$ and $1/(2a(1-a))$, respectively.
\end{theorem}

The interval in the finite statement is sufficient. For the midpoint
we will also give a sequence outside this interval on which the value
is exactly $2$ from the sixteenth copy onward.

\subsection{Four sites}
Fix $N\ge2$ and $0<v\le1/(6\sqrt N)$. Let
\begin{equation}\label{eq:moving}
 P(u)=\big((0,0),(1,u),(2,v),(3,0)\big),
 \qquad F(u)=F_N(P(u)),\quad \Delta_4(u)=\Delta(P(u)).
\end{equation}
The moving point is on the bottom edge at $u=0$.

\begin{theorem}[Motion across an edge]\label{thm:four}
For $|u|\le v/2$, put $s(t)=\sqrt{1+t^2}$. Then
\begin{equation}\label{eq:motion-cost}
 F(u)=\big[s(u)+s(v-u)+s(v)\big]\log N .
\end{equation}
The only minimizing merged widths are $N$ on $12,23,34$ and
one on $13,24,14$. The half-perimeter is constant for $0\le u\le v/2$.
At the boundary,
\begin{equation}\label{eq:two-derivatives}
 \Delta_4'(0)=0,\qquad F'(0)=-\frac{v}{\sqrt{1+v^2}}\log N<0 .
\end{equation}
Consequently $F(u)<F(0)$ for all sufficiently small positive $u$,
even though the convex hull is unchanged.
\end{theorem}

The theorem fixes $N$ and $v$ before varying $u$. The allowed range
of $v$ shrinks with $N$. On the outward side the half-perimeter
increases quadratically. The wire cost has a positive first-order
term in the distance moved.

\subsection{Relation to earlier bounds}

Bryant and Tupper \cite[\S6]{BT} reformulate the Euclidean spectral price in terms of mean-width diversity. Here we instead study the finite minimum cost of a single exact complex restriction with integer wire dimensions.

For a fixed placement and a fixed product $Y$ of shared indices, the
per-copy lower bound in \cite[Corollary~1.2]{ATG} applies to a broader
approximation model. In that setting $Y^{\otimes n}=Z_n+G_n+L_n$,
with $Z_n$ entrywise in $2^{-b_n}\Z$ and $G_n$ entrywise in
$2^{q_n}\Z$, where $b_n\ge0$ and $q_n\ge1$ are integers. If
$b_n/q_n\to0$ and $\|L_n\|_F/\|Y\|_F^n\to0$, and $Z_n$ is a sum of
$2^{o(n)}$ restrictions of wire products, the largest input cost is
at least $n w(Y)-o(n)$. Each shared index contributes its
half-perimeter times its number of bits to $w(Y)$. The entry condition
on $Z_n$ concerns the sum. For our one shared index, $w(Y)=\Delta(P)\log d$
and $\|D_k(d)\|_F=\sqrt d$. The fixed-placement bound alone does not
control the difference quotient in \eqref{eq:J}.

We impose $G_n=L_n=0$ and use one wire product throughout. We give
direct proofs, including a quantitative version of the coordinate
restriction of \cite[\S5.1]{Euc}, also used in \cite[Lemma~4.3]{ATG}.
The lower bounds allow arbitrary complex linear maps. Neither the
two-error estimate nor the angle estimate of \cite[Theorems~8.1
and~8.3]{ATG} is a premise.

On three sites the wire tensor is a matrix multiplication tensor.
Kopparty, Moshkovitz and Zuiddam \cite[Theorem~17]{KMZ} compute
its geometric rank and border subrank. Subrank asks for the largest
exact diagonal, whereas border subrank allows a limit of restrictions.
The distinction matters here. For example, their formula gives border
subrank $2m-1$ for widths $(m,m,2)$, $m\ge2$. In that family,
Proposition~\ref{prop:gap} below forces $N\le10(4m-2N)$ for an
exact diagonal of size $N$. The proof uses simultaneous compression
of matrix slices. We make no claim of priority based on this comparison.

\section{A rank obstruction at the endpoints}\label{sec:gap}

Let $x,y,z$ denote the widths on $AC,BC,AB$, respectively. Up to
a permutation of the local basis at $B$, the input in site order
$A,B,C$ is
\begin{equation}\label{eq:W}
 W(x,y,z)=
 \sum_{\alpha=1}^{x}\sum_{\beta=1}^{y}\sum_{s=1}^{z}
 e_{\alpha s}\otimes e_{\beta s}\otimes e_{\alpha\beta}.
\end{equation}
Call $(x,y,z)$ feasible if it admits an exact restriction to
$D_3(N)$. Each one-site flattening of the target has rank $N$.
A flattening is the matrix obtained by taking the indicated site as
the row index and the remaining sites as the column index. Local
linear maps cannot increase its rank. Thus
\begin{equation}\label{eq:cuts}
 xz\ge N,\qquad yz\ge N,\qquad xy\ge N .
\end{equation}
If $z\ge2$, the first two dimensions cannot both be close to $N$.
To see why, slice at $C$. The same $z$-dimensional factor occurs in
every slice. Its matrix algebra acts on both sides, but the target
slices are all diagonal.

\begin{lemma}\label{lem:approx}
Suppose $R\in\C^{N\times N}$ and $\rk[R,D]\le b$ for every diagonal
$D$, where $[R,D]=RD-DR$. Then there is a diagonal $D_0$ with
$\rk(R-D_0)\le3b$. If $R'$ satisfies the same hypothesis, then
$\rk[R,R']\le7b$.
\end{lemma}

\begin{proof}
Choose a nonsingular square submatrix $M=R_{I,J}$ of maximum order
$k$ among those with $I\cap J=\varnothing$. If there is no positive
such order, $R$ is diagonal. Otherwise the coordinate projection onto
$J$ has commutator with $R$ whose $I,J$ block is $M$, so $k\le b$.
Set
\[
 B_0=R_{:,J}M^{-1}R_{I,:},\qquad E=R-B_0 .
\]
Then $\rk B_0\le k$, and $E$ vanishes in rows $I$ and columns $J$.
For distinct $i,j$ outside $I\cup J$, append row $i$ and column $j$
to $M$. The new determinant is $\det(M)E_{ij}$ by the Schur
complement formula. It vanishes by maximality of $k$. After removing
the diagonal $D_0$ of $E$, all nonzero entries lie in rows $J$ or
columns $I$. Splitting off those rows first bounds the remaining
rank by $k+k$. Thus $\rk(R-D_0)\le3k$. The same conclusion holds
with $D_0=R$ in the diagonal case. Finally,
\[
 \rk[R,R']\le \rk[D_0,R']+2\rk(R-D_0)\le b+6b .
 \qedhere
\]
\end{proof}

\begin{proposition}[Endpoint dimension gap]\label{prop:gap}
For a feasible triple with $z\ge2$, set $p=xz-N$ and $q=yz-N$.
Then
\begin{equation}\label{eq:gap}
 N\le10(p+q).
\end{equation}
\end{proposition}

\begin{proof}
Let $A_0$ be the $N$ by $xz$ matrix of the map at $A$ and $B_0$ the
$yz$ by $N$ transpose of the map at $B$. All transposes are ordinary
transposes, since the contractions are bilinear. For every covector
$t=(t_i)$ at the output of $C$, contracting \eqref{eq:W} gives
\begin{equation}\label{eq:slice}
 F_t=M_t\otimes I_z,\qquad A_0 F_t B_0=D_t:=\diag(t).
\end{equation}
Here $(M_t)_{\alpha\beta}$ is the value of $t$ on the image of
$e_{\alpha\beta}$ at $C$. In particular $A_0,B_0$ are fixed for
all $t$. Conversely, knowing \eqref{eq:slice} on the coordinate
covectors determines a map at $C$ by using the entries of these
$N$ matrices as its rows. This recovers the full tensor identity.

Let $U=F_{\one}B_0$ and $V=A_0 F_{\one}$. Then $A_0U=VB_0=I_N$.
The projections $UA_0$ and $B_0V$ have rank $N$, so the complementary
projections have ranks $p,q$. For $H\in\C^{z\times z}$ set
\[
 T_H=I_x\otimes H,\qquad S_H=I_y\otimes H,\qquad
 R_H=A_0T_HU=VS_HB_0 .
\]
The last equality follows from $T_HF_t=F_t S_H$. Using the two
expressions for $R_H$ in the two products gives
\[
 [R_H,D_t]
 =A_0T_H(UA_0-I)F_tB_0+A_0F_t(I-B_0V)S_HB_0 .
\]
Its rank is at most $b=p+q$. Since $t$ ranges over all covectors,
Lemma~\ref{lem:approx} gives $\rk[R_H,R_J]\le7b$ for every $H,J$.
The defect of multiplication satisfies
\[
 R_H R_J-R_{HJ}=A_0T_H(UA_0-I)T_JU .
\]
This has rank at most $p$. Reversing $H,J$ and subtracting shows
that $\rk R_{[H,J]}\le7b+2p$, by linearity in the subscript.

Take $H=\diag(1,\ldots,z)$ and $J e_i=e_{i+1}$, with indices
cyclically ordered. The commutator is a weighted cyclic shift with
weights $1,\ldots,1,1-z$, all nonzero. Hence $T_{[H,J]}$ is invertible.
As $U$ is injective and $\dim\ker A_0=p$, we have
\[
 N-p\le \rk(A_0T_{[H,J]}U)=\rk R_{[H,J]}\le7b+2p .
\]
Thus $N\le7b+3p\le10b$.
\end{proof}

\begin{corollary}\label{cor:log}
For a feasible triple put
\[
 e_A=\log(xz/N),\qquad e_B=\log(yz/N),\qquad E=e_A+e_B .
\]
Then $e_A,e_B\ge0$ and $\log z\le6NE$. If $z\ge2$ then
$E\ge\log(11/10)>1/8$.
\end{corollary}

\begin{proof}
For $z=1$ the first assertions follow from \eqref{eq:cuts}.
For $z\ge2$, \eqref{eq:gap} gives
\[
 2^E=(1+p/N)(1+q/N)\ge1+(p+q)/N\ge11/10 .
\]
Since $(11/10)^8>2$, we obtain $E>1/8$. Also $xy\ge N$ gives
$2\log z\le E+\log N$. Using $\log N\le N$ and $N\ge1$ yields
$2\log z\le E+8NE\le12NE$.
\end{proof}

\section{The finite price of a triangle}\label{sec:triangle}

\begin{lemma}[An exact coordinate restriction]\label{lem:extraction}
For each integer $N\ge2$ there is an integer $s\ge1$ such that
$W(s,s,s)$ restricts to $D_3(N)$ and
\begin{equation}\label{eq:extract}
  2\log s\le T+18\sqrt T,\qquad T=\log N .
\end{equation}
The local maps may each keep a set of basis vectors, relabel them
injectively, and send the remaining vectors to zero.
\end{lemma}

\begin{proof}
First let $M$ be a positive integer, $s=3M$, and let $B_*\subset[M]$
contain no nonconstant three-term arithmetic progression. In
\eqref{eq:W} name the edge labels so that the sites see $(i,j)$,
$(j,k)$ and $(i,k)$. Following \cite[\S5.1]{Euc}, keep respectively
the pairs satisfying
\[
  j-i\in B_*,\qquad k-j\in B_*,\qquad k-i\in 2B_*,
\]
where $2B_*=\{2b:b\in B_*\}$. The mean of the first two differences
lies in $B_*$, so the differences coincide. Each surviving pair
determines the whole triple. At least $M|B_*|$ triples survive, since
$i\in[M]$ and $b\in B_*$ give $(i,i+b,i+2b)\in[s]^3$. Select any
$N$ of the surviving triples once $M|B_*|\ge N$. At each site keep
only their pairs and use a common numbering by $[N]$. Deleting pairs
cannot introduce a new triple, and the uniqueness just proved
prevents any selected pair from belonging to an unselected survivor.

For completeness we give the size calculation for the sphere
construction of Behrend \cite{Behrend}. Take
\[
 k_0=\ceil{\sqrt T}+1,\quad
 p=\max\!\left\{1,\ceil{\frac{T-k_0+\log k_0}{2k_0-2}}\right\},
 \quad b_0=2^p,\quad M=(2b_0)^{k_0}.
\]
In $\{0,\ldots,b_0-1\}^{k_0}$ there are at most $k_0 b_0^2$ possible
squared norms. Choose a largest level set, encode its vectors as
base-$2b_0$ integers, and add one to each integer. This gives a set
$B_*\subset[M]$ of size at least $b_0^{k_0-2}/k_0$. An equality
of the form $a+c=2b$ cancels the added ones and has no carries on
either side. The corresponding middle vector is the midpoint of two
vectors on the same sphere. Its squared norm is smaller by one
quarter of their squared distance unless the two vectors coincide.

Now $\log(M|B_*|)\ge k_0+(2k_0-2)p-\log k_0\ge T$.
Since $\log k_0\le k_0$ and $k_0-1\ge\sqrt T$, we have
$p\le1+\sqrt T/2$. Using $k_0\le\sqrt T+2$ and $T\ge1$ gives
\[
 2\log s=2\log3+2k_0(1+p)
 \le T+6\sqrt T+8+2\log3\le T+18\sqrt T .
 \qedhere
\]
\end{proof}

\begin{proposition}\label{prop:triangle}
For $N\ge2$, $0<a<1$ and $h\in\R$, we have
\begin{equation}\label{eq:squeeze}
 \Delta T\le F_N(a,h)
 \le\min\{(1+2\delta)T,\ \Delta(T+18\sqrt T)\}.
\end{equation}
If $0\le\delta\le\mu/(20N)$, then $F_N(a,h)=(1+2\delta)T$,
and every minimizing triple is $(N,N,1)$.
\end{proposition}

\begin{proof}
The first upper bound uses the path $A,C,B$. In the second use
Lemma~\ref{lem:extraction} and $(1+l+r)\log s=2\Delta\log s$.
For the lower bound the cost of any feasible triple can be written
in terms of the three cuts as
\[
 c=l\log x+r\log y+\log z
   =(l-\delta)\log(xz)+(r-\delta)\log(yz)+\delta\log(xy).
\]
The triangle inequalities make all three coefficients nonnegative.
They sum to $\Delta$, so \eqref{eq:cuts} gives $c\ge\Delta T$.

For the last assertion, compare $c$ directly with the path cost.
With the notation of Corollary~\ref{cor:log},
\begin{align}
 c-(l+r)T
   &=l e_A+r e_B-2\delta\log z \notag\\
   &\ge(\mu-12N\delta)(e_A+e_B).\label{eq:path-gap}
\end{align}
The coefficient is at least $2\mu/5>0$ in the stated range.
Equality requires $e_A=e_B=0$, hence $\log z=0$ by the corollary.
This forces $x=y=N$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:triangle}]
At $h=0$ the two bounds in \eqref{eq:squeeze} agree at $T$.
For $|h|\le H$, the inequalities $l\le a+|h|$ and
$r\le1-a+|h|$ give $\Delta\le1+H$. Dividing \eqref{eq:squeeze}
by $T$ proves \eqref{eq:strip}. For fixed $h\ne0$ we have
\begin{equation}\label{eq:large}
 1\le J_n(h)\le 1+\frac{18\Delta}{\delta\sqrt T}.
\end{equation}
Here $T=n\log d\to\infty$, so the inner limit in the first order
is $1$ at every nonzero height. For fixed $n$, continuity of
$\delta$ at zero and Proposition~\ref{prop:triangle} instead give
$J_n(h)=2$ on a punctured neighborhood of zero. This proves
\eqref{eq:orders} without any interchange of limits.

For $b>0$, rationalizing twice gives
\begin{equation}\label{eq:remainder}
 0\le \frac{h^2}{2b}-\big(\sqrt{b^2+h^2}-b\big)
 =\frac{h^4}{2b(\sqrt{b^2+h^2}+b)^2}
 \le\frac{h^4}{8b^3}.
\end{equation}
Taking $b=a,1-a$ yields
\[
 0\le\frac{h^2}{4a(1-a)}-\delta(a,h)
 \le\frac{h^4}{16}\left(\frac1{a^3}+\frac1{(1-a)^3}\right).
\]
The remainder is uniform for $a$ in compact subintervals of $(0,1)$.
Finally $(f_n(h)-1)/h^2=J_n(h)\delta(a,h)/h^2$.
The asserted coefficients follow by taking the limits in the
indicated orders.
\end{proof}

\subsection{A simultaneous limit at the midpoint}
At $a=1/2$, the two sloping edges have common length $l=1/2+\delta$.
If a feasible cost is at most $2lT$, then $xy\ge N$ implies
$\log z\le lT$. For $z\ge2$, Corollary~\ref{cor:log} gives
\[
 c-2lT=l(e_A+e_B)-2\delta\log z
 \ge l\big(\log(11/10)-2\delta T\big).
\]
Consequently the path is uniquely optimal in merged widths as soon
as $2\delta T<\log(11/10)$. Indeed, this inequality rules out $z\ge2$
and \eqref{eq:cuts} then forces $x,y\ge N$.

\begin{corollary}\label{cor:path}
Take $a=1/2$, $d=2$, $\delta_n=2^{-n/2}$ and
$h_n=\sqrt{\delta_n+\delta_n^2}$. For every integer $n\ge16$,
\[
 F_{2^n}(1/2,h_n)=(1+2\delta_n)n,\qquad J_n(h_n)=2 .
\]
The unique minimizing widths are $(2^n,2^n,1)$.
\end{corollary}

\begin{proof}
The common length is $\sqrt{1/4+h_n^2}=1/2+\delta_n$, so
$\delta(1/2,h_n)=\delta_n$. Here $T=n$ and $2n\,2^{-n/2}=1/8$
at $n=16$. The ratio of consecutive terms is $(n+1)/(n\sqrt2)<1$
for $n\ge16$. Since $1/8<\log(11/10)$, the preceding criterion applies.
\end{proof}

This starting index is sufficient. The estimate \eqref{eq:large}
also gives $J_n(h_n)\to1$ when $h_n\to0$, $h_n\ne0$ eventually,
and $\delta(a,h_n)\sqrt T\to\infty$. These two calculations leave
an interval of rates at which they do not determine the optimum.

\section{Four sites and a moving hull}\label{sec:four}

Fix an ordering of four distinct sites. Let $d_i=d_{i,i+1}$,
$D=d_1+d_2+d_3$, and $\sigma=\min_i d_i$. For a nonconsecutive
pair define the saving in length by
\[
 b_{ij}=\sum_{k=i}^{j-1}d_k-d_{ij}\quad(j\ge i+2),\qquad
 B=\max\{b_{13},b_{24},b_{14}\}.
\]
All these savings are nonnegative.

\begin{proposition}[Optimality of the ordered path]\label{prop:four}
For $N\ge2$, if $B<\sigma/(12N)$, then
$F_N(P)=D\log N$. Among feasible inputs, equality holds precisely
when the successive widths are $N,N,N$ and all other widths are one.
\end{proposition}

\begin{proof}
For a feasible input with widths $w_{ij}$ put
\[
 R_k=\prod_{i\le k<j} w_{ij},\qquad e_k=\log(R_k/N)
 \quad(k=1,2,3).
\]
The cut after site $k$ flattens the input to a matrix of rank $R_k$.
Indeed the crossing factors together give an identity matrix of
that size, and the two sides also carry fixed nonzero local vectors.
The target has rank $N$ on each cut, so $e_k\ge0$.

Group the sites before an internal site $v$ into one party, keep
$v$ alone and group the later sites into a third party. Compose the
maps on each side with the map retaining only equal output labels
and identifying $e_j^{\otimes r}$ with $e_j$ on $r$ grouped sites.
The target becomes $D_3(N)$. Internal wires supply fixed vectors
that can be inserted into the grouped maps. This produces a necessary
three-site test for any four-site restriction. Its widths from the
left and right groups to $v$ and across $v$ are, respectively,
\[
\begin{array}{c|ccc}
 v & x & y & z_v\\ \hline
 2 & w_{12} & w_{23}w_{24} & w_{13}w_{14}\\
 3 & w_{13}w_{23} & w_{34} & w_{14}w_{24}
\end{array}
\]
Thus $xz_v=R_{v-1}$ and $yz_v=R_v$. By Corollary~\ref{cor:log},
\[
 \log w_{13}+\log w_{24}+\log w_{14}
 \le\log z_2+\log z_3
 \le6N(e_1+2e_2+e_3)\le12N\sum_{k=1}^3 e_k .
\]
Charge each edge for all successive gaps it crosses, then
subtract the saving on each nonconsecutive edge. This gives
\begin{align*}
 \cost_P(w)-D\log N
 &=\sum_{k=1}^3 d_k e_k-\sum_{j\ge i+2} b_{ij}\log w_{ij}\\
 &\ge(\sigma-12NB)\sum_{k=1}^3 e_k .
\end{align*}
The hypothesis makes the coefficient positive. The path construction
attains zero excess. Any equality requires $e_1=e_2=e_3=0$,
hence $z_2=z_3=1$. The three cut products now give precisely the
claimed successive widths.
\end{proof}

\begin{figure}[b]
\centering
\begin{tikzpicture}[x=1.90cm,y=1.68cm,font=\small,
  site/.style={circle,fill=black,inner sep=1.60pt},
  hull/.style={fill=ink!6,draw=ink!80,line width=.65pt},
  route/.style={draw=wire,line width=1.45pt,line join=round}]
\begin{scope}
 \coordinate (a) at (0,0);
 \coordinate (b) at (1,-.35);
 \coordinate (c) at (2,1);
 \coordinate (d) at (3,0);
 \path[hull] (a)--(b)--(d)--(c)--cycle;
 \draw[gray,dashed] (a)--(d);
 \draw[route] (a)--(b)--(c)--(d);
 \node[site,label=left:$P_1$] at (a) {};
 \node[site,label=below:$P_2$] at (b) {};
 \node[site,label=above:$P_3$] at (c) {};
 \node[site,label=right:$P_4$] at (d) {};
 \node at (1.5,-.98) {$u<0$};
\end{scope}
\begin{scope}[xshift=7.44cm]
 \coordinate (a) at (0,0);
 \coordinate (b) at (1,.27);
 \coordinate (c) at (2,1);
 \coordinate (d) at (3,0);
 \path[hull] (a)--(d)--(c)--cycle;
 \draw[route] (a)--(b)--(c)--(d);
 \node[site,label=left:$P_1$] at (a) {};
 \node[site] at (b) {};
 \draw[thin] (1,.19)--(1,-.19) node[below] {$P_2$};
 \node[site,label=above:$P_3$] at (c) {};
 \node[site,label=right:$P_4$] at (d) {};
 \node at (1.5,-.98) {$0<u<v/2$};
\end{scope}
\end{tikzpicture}
\caption{The heavy path remains optimal on both sides of the crossing.
The shading shows the convex hull. The dashed segment on the left
becomes a hull edge on the right. Vertical distances are exaggerated.}
\label{fig:crossing}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:four}]
For the points in \eqref{eq:moving}, $\sigma\ge1$. Each chord is
at least as long as its horizontal projection, and each successive
edge has length at least one. Since $\sqrt{1+t^2}\le1+t^2/2$,
\begin{equation}\label{eq:region}
 B\le D-3
 \le\frac{u^2+(v-u)^2+v^2}{2}
 \le\frac{7v^2}{4}\le\frac{7}{144N}<\frac{\sigma}{12N}.
\end{equation}
Proposition~\ref{prop:four} proves \eqref{eq:motion-cost} and the
width assertion. Differentiating the displayed cost with $v,N$
fixed gives the derivative in \eqref{eq:two-derivatives}.

The vertical section of the triangle $P_1P_3P_4$ at the first
coordinate $1$ is exactly $[0,v/2]$ in the second coordinate.
Thus for $0\le u\le v/2$,
\[
 \Delta_4(u)=\Delta_4(0)=\tfrac12\left(3+\sqrt{4+v^2}+s(v)\right).
\]
For $u<0$, $P_2$ lies below the base. Each line through $P_1P_2$
or $P_2P_4$ has the other two vertices above it, and $P_2$ lies
below both upper supporting lines. The base is therefore replaced
by $P_1P_2$ and $P_2P_4$ as in Figure~\ref{fig:crossing}. It follows
that
\[
 \Delta_4(u)-\Delta_4(0)=
 \tfrac12\big(\sqrt{1+u^2}+\sqrt{4+u^2}-3\big).
\]
Applying \eqref{eq:remainder} with $b=1,2$ shows that the absolute
difference between this expression and $3u^2/8$ is at most
$9u^4/128$. Hence both one-sided derivatives of $\Delta_4$ vanish.
The strict sign of $F'(0)$ gives $F(u)<F(0)$ for sufficiently small
$u>0$ and $F(u)>F(0)$ for sufficiently small $u<0$.
\end{proof}

\section*{Scope and verification}
The two theorems concern a single exact restriction at the specified
sites. A useful distinction is visible in \eqref{eq:path-gap}. The
extra dimension required by a wire can be estimated before assigning
the Euclidean lengths. The length saving can then be compared with
this dimension cost, even when a site crosses the boundary of the hull.
No asymptotic upper bound for an arbitrary fixed four-site layout is
asserted here.

The accompanying proof-status table identifies the Lean declarations
for the two theorems and Corollary~\ref{cor:path}. The direct argument
from Proposition~\ref{prop:gap} is used here for both geometries.
The original formal proofs of the finite path criteria use a capacity
bound. Kernel checking applies to the formal statements. The comparison
with this exposition is provisional. AI reviews of the correspondence have come from a
single model family. Independent peer review remains outstanding.

\medskip
\noindent\textit{Contribution and AI disclosure.}
Xi-jia SHEN initiated and organized this AI-directed research and is the submitting contributor. AI systems carried out the main mathematical derivations, Lean formalization, checking and drafting. The text is primarily AI-generated; no part of the proof has been checked and understood by a human at the time of submission. The Lean kernel checks the stated formal propositions; the correspondence between these and the prose is provisional. The \href{https://github.com/shenxijia6-lang/atg-finite-scale-notes/tree/0904e64a4579ede64afc482d8610aa27dce7ae8e}{public repository} provides the pinned formalization and proof-status table.

\end{document}